\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Weighted forests bound the quenched free energy of random-sign Ising models},pdfauthor={Yan Ru Pei},pdfkeywords={spin glass, quenched free energy, arboreal gas, forest polynomial, deletion-contraction, bond percolation, Sherrington-Kirkpatrick model, Lean}}
\newcommand{\E}{\mathbb E}

\newcommand{\pr}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\hZ}{\widehat Z}
\newcommand{\ZF}{Z^{\mathrm F}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\title{\bfseries Weighted forests bound the quenched free energy\\of random-sign Ising models}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 22, 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25537333}{doi:10.5281/zenodo.25537333}}
\begin{document}
\maketitle
\begin{abstract}
Give every coupling $K_e$ of an Ising model on a finite multigraph an independent fair sign. We prove that the average of $\log\widehat Z$, where $\widehat Z$ is the partition function divided by $2^{|V|}$, is at least half the logarithm of the generating function of forests with edge weights $\sinh^2K_e$. Equality holds exactly when no two cycles of edges with nonzero coupling share an edge. In terms of bond percolation, the annealed average $\log\mathbb E\widehat Z$ exceeds the quenched average $\mathbb E\log\widehat Z$ by at most $-\frac12\log\pr(\text{no cycle is open})$, where edge $e$ is open with probability $\tanh^2K_e$. For the Sherrington--Kirkpatrick model with $\pm$ couplings the bound is sharp up to $o(1)$ at every inverse temperature below one. The same inequality holds for Gaussian couplings with their variances as edge weights. The proof is a deletion--contraction step for the quenched free energy, in which the forest measure supplies the mixing weight and concavity of the logarithm supplies the sign. The inequality, the exact step and the equality case are also checked in Lean~4.
\end{abstract}

\section{Two generating functions around a quenched average}

Let $G=(V,E)$ be a finite multigraph. Loops and parallel edges are allowed. Fix real couplings $K_e$ and independent fair signs $\eps_e$, and write
\[
 \hZ_\eps(G)=2^{-|V|}\sum_{\sigma\in\{-1,1\}^V}\exp\Bigl(\sum_{e=ij\in E}\eps_eK_e\sigma_i\sigma_j\Bigr).
\]
Free energy here means $\log\hZ$, without the usual factor $-1/\beta$. The quenched average $\E\log\hZ_\eps$ is what a typical sample sees. The annealed average is simple. Averaging over the signs first gives $\E\hZ_\eps=\prod_e\cosh K_e$, so by Jensen's inequality
\begin{equation}\label{eq:annealed}
 \E\log\hZ_\eps(G)\le\sum_{e\in E}\log\cosh K_e
 =\tfrac12\log\sum_{A\subseteq E}\ \prod_{e\in A}y_e,\qquad y_e=\sinh^2K_e .
\end{equation}
The last expression sums over \emph{all} sets of edges. We show that keeping only the sets without a cycle turns the upper bound into a lower bound. Let
\[
 \ZF_G(y)=\sum_{F\subseteq E\text{ a forest}}\ \prod_{e\in F}y_e
\]
be the forest polynomial. A forest contains no loop and at most one of several parallel edges. The normalized weights $\prod_{e\in F}y_e/\ZF_G(y)$ define a random forest, also called the arboreal gas \cite{BCHS}. We write $\pr^{\mathrm F}_G$ for its law.

\begin{theorem}\label{th:main}
For every finite multigraph $G$ and all real $K_e$,
\begin{equation}\label{eq:main}
 \E\log\hZ_\eps(G)\ \ge\ \tfrac12\log\ZF_G(y),\qquad y_e=\sinh^2K_e .
\end{equation}
Equality holds if and only if no two different cycles made of edges with $K_e\ne0$ share an edge. Here a loop is a cycle of length one and two parallel edges form a cycle of length two.
\end{theorem}

The percolation form of the theorem compares the two averages directly. Open each edge independently with probability $p_e=\tanh^2K_e=y_e/(1+y_e)$. Since $\prod_e\cosh^2K_e=\prod_e(1+y_e)$, the ratio $\ZF_G(y)/\prod_e(1+y_e)$ is the probability that the open edges form a forest.

\begin{corollary}\label{co:perc}
In this percolation model,
\begin{equation}\label{eq:perc}
 0\le\sum_e\log\cosh K_e-\E\log\hZ_\eps(G)\le-\tfrac12\log\pr(\text{no cycle is open})
 \le-\tfrac12\sum_{C}\log\Bigl(1-\prod_{e\in C}\tanh^2K_e\Bigr),
\end{equation}
where $C$ runs over the cycles of $G$, loops and pairs of parallel edges included.
\end{corollary}
\begin{proof}
The first two inequalities are \eqref{eq:annealed} and \eqref{eq:main}. The events that a given cycle is not fully open are decreasing in the open set. By Harris's inequality \cite{Harris} the probability that all of them occur is at least the product of their probabilities.
\end{proof}

The logarithm of a partition function is hard to average because the signs around different cycles interact. Theorem~\ref{th:main} says that, in the direction of a lower bound, all of this interaction is dominated by an event for independent edges. For a single cycle nothing is lost.

For a single forest the bound was known. The quenched average of $\log\hZ$ increases with the strength of every symmetric coupling, by a theorem of Contucci and Lebowitz \cite[Theorem~1]{CL}. Switching off all couplings outside a forest $T$ therefore gives $\E\log\hZ_\eps\ge\sum_{e\in T}\log\cosh K_e$. If $T$ is a spanning tree of a connected graph, this is half the logarithm of the part of $\ZF_G$ made of subsets of $T$. Theorem~\ref{th:main} adds the forests of all other trees inside the same logarithm. For instance, if $G$ is connected with equal couplings $K>0$ and $\tau(G)$ spanning trees, keeping only the spanning trees gives
\[
 \E\log\sum_{\sigma}\exp\Bigl(K\sum_{e=ij}\eps_e\sigma_i\sigma_j\Bigr)\ \ge\ |V|\log2+(|V|-1)\log\sinh K+\tfrac12\log\tau(G).
\]

\paragraph{Relation to earlier work.}
For Gaussian couplings, joint concavity of $\E\log\hZ$ in the variances \cite{PeiConc} gives another lower bound, by averaging over spanning trees. On a triangle with equal variances the forest bound of Corollary~\ref{co:gauss} is the better one when the variance is small, and the tree average is better when it is large. So Corollary~\ref{co:gauss} is not optimal in general.

Percolation with $p_e=\tanh^2K_e$ also appears in work on synchronization. Abbe and Boix-Adser\`a \cite{AB} and Polyanskiy and Wu \cite{PW} bound the information that noisy edge observations carry about pairs of spins by connection probabilities. In that language, the difference $\sum_e\log\cosh K_e-\E\log\hZ_\eps(G)$ in \eqref{eq:perc} is the relative entropy of uniform signs with respect to the planted signs $\eps_{ij}=\tau_i\tau_j\eta_{ij}$, where $\tau$ is uniform and $\eta_{ij}$ are independent signs with mean $\tanh K_{ij}$. Corollary~\ref{co:perc} bounds it by the probability of a cycle instead of a connection. Bencs, Borb\'enyi and Csikv\'ari \cite[Proposition~5.1]{BBC} write the forest polynomial as an expected determinant over biased random signs. That identity contains no Ising model and no averaged logarithm. We are not aware of an earlier statement of Theorem~\ref{th:main} or of the recursion in Theorem~\ref{th:step}.

The theorem compares free energies. It gives no bound on spin correlations at the same couplings, and nothing here decides whether a spin glass orders.

\section{One edge at a time}

Put
\[
 \Phi_G=\E\log\hZ_\eps(G)-\tfrac12\log\ZF_G(y).
\]
For an edge $e=ij$ with $i\ne j$, let $G-e$ be the graph without $e$, and let $G/e$ be the graph in which $e$ is removed and $i,j$ are identified. Other edges between $i$ and $j$ become loops of $G/e$ and are kept. Write $\langle\cdot\rangle$ for the Gibbs average on $G-e$ with the signs of its edges, and
\[
 m=\langle\sigma_i\sigma_j\rangle,\qquad a=1-m^2,\qquad
 \bar p=\pr^{\mathrm F}_{G-e}(i,j\text{ lie in different trees}).
\]
Then $|m|<1$, because $i\ne j$ and the couplings are finite, and $\bar p>0$, because the empty forest has weight one.

\begin{lemma}\label{le:step}
For every edge $e=ij$ with $i\ne j$,
\begin{align}
 \E\log\hZ_\eps(G)&=\E\log\hZ_\eps(G-e)+\tfrac12\E\log(1+y_ea),\label{eq:add}\\
 \E\log\hZ_\eps(G/e)&=\E\log\hZ_\eps(G-e)+\tfrac12\E\log a,\label{eq:con}\\
 \ZF_G&=\ZF_{G-e}\,(1+y_e\bar p),\qquad \ZF_{G/e}=\ZF_{G-e}\,\bar p.\label{eq:for}
\end{align}
\end{lemma}
\begin{proof}
For $\tau=\pm1$ and a sign $s$ we have $e^{sK_e\tau}=\cosh K_e+s\tau\sinh K_e$. Hence $\hZ(G)=\hZ(G-e)(\cosh K_e+sm\sinh K_e)$ when $e$ has sign $s$. Averaging the logarithm over $s$ gives $\frac12\log(\cosh^2K_e-m^2\sinh^2K_e)=\frac12\log(1+y_ea)$, which is \eqref{eq:add}.

The configurations of $G/e$ are those of $G-e$ with $\sigma_i=\sigma_j$, and the exponents agree. There is one vertex less, so
$\hZ(G/e)=2\hZ(G-e)\,\langle\mathbf 1\{\sigma_i=\sigma_j\}\rangle=\hZ(G-e)(1+m)$. Now flip the signs of all edges of $G-e$ that join $i$ to another vertex. This preserves the law of the signs. The substitution $\sigma_i\to-\sigma_i$ shows that it preserves $\hZ(G-e)$ and replaces $m$ by $-m$. Therefore $\E\log(1+m)=\frac12\E\log(1+m)(1-m)=\frac12\E\log a$, which is \eqref{eq:con}.

A forest of $G$ that avoids $e$ is a forest of $G-e$. A forest that uses $e$ is $F\cup\{e\}$ for a forest $F$ of $G-e$ in which $i$ and $j$ lie in different trees. These $F$ are exactly the forests of $G/e$. This proves \eqref{eq:for}.
\end{proof}

The flip in the second paragraph is the gauge symmetry of the model \cite{Toulouse,Nishimori}. It is the only place where the fairness of the signs enters, apart from the average over $s$.

\begin{theorem}\label{th:step}
Let $e=ij$ with $i\neq j$, and let $\lambda=y_e\bar p/(1+y_e\bar p)$, the probability that the random forest of $G$ uses $e$. With $\rho=a/\bar p$,
\begin{equation}\label{eq:mix}
 \Phi_G=(1-\lambda)\,\Phi_{G-e}+\lambda\,\Phi_{G/e}+\tfrac12J,\qquad
 J=\E\bigl[\log(1-\lambda+\lambda\rho)-\lambda\log\rho\bigr]\ge0 .
\end{equation}
\end{theorem}
\begin{proof}
Since $(1+y_ea)/(1+y_e\bar p)=1-\lambda+\lambda\rho$, Lemma~\ref{le:step} gives
\[
 \Phi_G-\Phi_{G-e}=\tfrac12\E\log(1-\lambda+\lambda\rho),\qquad
 \Phi_{G/e}-\Phi_{G-e}=\tfrac12\E\log\rho .
\]
Subtract $\lambda$ times the second identity from the first. Concavity of the logarithm, applied to the points $1$ and $\rho$ with weights $1-\lambda$ and $\lambda$, gives $J\ge0$.
\end{proof}

\begin{proof}[Proof of the inequality \eqref{eq:main}]
Induct on the number of edges that are not loops. If all edges are loops then $\log\hZ_\eps=\sum_e\eps_eK_e$ has mean zero and $\ZF_G=1$, so $\Phi_G=0$. Otherwise pick an edge that is not a loop. Both $G-e$ and $G/e$ have fewer such edges, and \eqref{eq:mix} writes $\Phi_G$ as a convex combination of nonnegative numbers plus $J/2\geq 0$.
\end{proof}

Iterating \eqref{eq:mix} reveals the edges of the random forest one by one. Thus $\Phi_G$ is half the expected sum of the Jensen gaps met along this exploration, whatever the order of the edges. An edge that has become a loop by the time it is reached is not in the forest and is skipped.

\section{When is nothing lost?}

Loops change neither side of \eqref{eq:main}, and neither do edges with $K_e=0$. A loop shares no edge with another cycle. So assume that there are no loops and no zero couplings. Two different cycles with a common edge lie in one block, and that block is not a cycle. Conversely, a block that is neither an isolated vertex, an edge nor a cycle contains a theta graph (see below), and two of its three cycles share an edge. Hence no two cycles share an edge exactly when every block is an isolated vertex, a single edge or a cycle.

\paragraph{Edges and cycles give equality.}
If $G$ is the union of $G_1$ and $G_2$ with at most one common vertex, then $\hZ_\eps(G)=\hZ_\eps(G_1)\hZ_\eps(G_2)$, because the sum over the spins of $G_2$ does not depend on the spin of a common vertex. The forest polynomial factorizes as well. So $\Phi$ is a sum over blocks, and isolated vertices contribute zero. For a single edge, $\hZ_\eps=\cosh K_e$ and $\ZF=1+y_e=\cosh^2K_e$. For a cycle $C$ put $c=\prod_{e\in C}\cosh K_e$ and $t=\prod_{e\in C}\tanh K_e$. Then $\hZ_\eps=c(1+st)$, where $s$ is the product of the signs, and $\E\log\hZ_\eps=\log c+\frac12\log(1-t^2)$. All proper subsets of $C$ are forests, so $\ZF=\prod_e(1+y_e)-\prod_ey_e=c^2(1-t^2)$. Hence $\Phi=0$ in both cases.

\paragraph{Any other block gives strict inequality.}
A block that is neither an isolated vertex, an edge nor a cycle contains a theta graph $\Theta$, that is, two vertices $u\neq v$ joined by three paths that share only their ends. All edges outside $\Theta$ can be deleted one at a time. Each deletion satisfies $\Phi_G\ge(1-\lambda)\Phi_{G-e}$ with $\lambda<1$, by \eqref{eq:mix} and the inequality already proved. It remains to show $\Phi_\Theta>0$.

Let $e=ij$ be an edge of one of the three paths. In $\Theta-e$ the other two paths form a cycle through $u$ and $v$, and the rest of the first path hangs off this cycle at $u$ and at $v$. The correlation of $\sigma_i$ and $\sigma_j$ is the product of the factors $\pm\tanh K$ along the hanging pieces times $\langle\sigma_u\sigma_v\rangle$ in the cycle. So $m^2=r\langle\sigma_u\sigma_v\rangle^2$ with a constant $r\in(0,1]$. Let $\alpha,\beta\in(0,1)$ be the products of $|\tanh K|$ along the two paths of the cycle, with $\alpha\ge\beta$. Depending on the product of the signs around the cycle,
\[
 |\langle\sigma_u\sigma_v\rangle|=\frac{\alpha+\beta}{1+\alpha\beta}\qquad\text{or}\qquad\frac{\alpha-\beta}{1-\alpha\beta},
\]
each with probability $\frac12$. These differ, since $(\alpha+\beta)(1-\alpha\beta)-(\alpha-\beta)(1+\alpha\beta)=2\beta(1-\alpha^2)>0$. Hence $\rho$ takes two values and at least one of them is not $1$. As $0<\lambda<1$, strict concavity of the logarithm gives $J>0$, and $\Phi_\Theta\ge J/2>0$. This completes the proof of Theorem~\ref{th:main}.\qed

\section{Other couplings}

Suppose that the couplings $J_e$ are independent, symmetric about zero and integrable. Conditionally on their absolute values the signs are fair, so \eqref{eq:main} gives $\E\log\hZ_J\ge\frac12\E\log\ZF_G(\sinh^2J)$. For Gaussian couplings there is also a bound without a random forest polynomial.

\begin{corollary}\label{co:gauss}
Let $J_e$ be independent centered Gaussian variables with variances $y_e$. Then $\E\log\hZ_J(G)\ge\frac12\log\ZF_G(y)$.
\end{corollary}
\begin{proof}
Replace each edge $e$ by $N$ parallel edges with couplings $\sqrt{y_e/N}$ and independent fair signs. A forest uses at most one of them, so the forest polynomial of the new graph is $\ZF_G(y^{(N)})$ with $y^{(N)}_e=N\sinh^2\sqrt{y_e/N}\to y_e$. The spins see only the sums $J^{(N)}_e$ of the $N$ signed couplings, which have variance $y_e$ and converge jointly in law to $J$. The function $J\mapsto\log\hZ_J(G)$ is continuous and bounded in absolute value by $\sum_e|J_e|$. The second moments of $J^{(N)}$ are bounded, so the means converge. Now let $N\to\infty$ in \eqref{eq:main}.
\end{proof}

\section{The Sherrington--Kirkpatrick model}

The bound can be sharp on graphs that are far from cacti. Take the complete graph on $n$ vertices with $K_e=\beta/\sqrt n$ and put
\[
 X_n=\hZ_\eps/\E\hZ_\eps,\qquad \mu(\beta)=\tfrac14\Bigl(\log(1-\beta^2)+\beta^2+\tfrac12\beta^4\Bigr).
\]

\begin{corollary}\label{co:sk}
For every $0<\beta<1$, $\E\log X_n\to\mu(\beta)$ as $n\to\infty$. Each upper bound for $-\E\log X_n$ in \eqref{eq:perc} also converges to $-\mu(\beta)$.
\end{corollary}
\begin{proof}
There are at most $n^k/(2k)$ cycles of length $k$ and none with $k<3$. Put $p=\tanh^2(\beta/\sqrt n)\le\beta^2/n$. The last bound in \eqref{eq:perc} and $-\log(1-x)\le x/(1-x)$ give
\[
 -\E\log X_n\le-\tfrac12\log\pr(\text{no cycle is open})
 \le\frac1{2(1-p^3)}\sum_{k\ge3}\frac{(np)^k}{2k}
 \le\frac1{2(1-p^3)}\sum_{k\ge3}\frac{\beta^{2k}}{2k}
 \longrightarrow-\mu(\beta).
\]
For the other direction, $\log X_n$ converges in law to a Gaussian variable with mean $\mu(\beta)$ and variance $-2\mu(\beta)$. This follows from Proposition~2.2(i) of Aizenman, Lebowitz and Ruelle \cite{ALR}, whose assumptions include fair signs; see also \cite[Theorem~1.1]{CHL}. Since $\E X_n=1$, the positive parts of $\log X_n$ are uniformly integrable. Fatou's lemma for the negative parts gives $\limsup_n\E\log X_n\le\mu(\beta)$. With the display, $\E\log X_n\to\mu(\beta)$. The bound $-\frac12\log\pr(\text{no cycle is open})$ and the cycle bound in \eqref{eq:perc} both lie between $-\E\log X_n$ and a sequence tending to $-\mu(\beta)$, so they converge to $-\mu(\beta)$ as well.
\end{proof}

So for $\beta<1$ the annealed average exceeds the quenched one by $-\frac12\log\pr(\text{no cycle is open})+o(1)$, where the open edges form a sparse random graph with mean degree about $\beta^2$. The limit diverges as $\beta$ increases to one.

\section{Formal verification}

Theorems~\ref{th:main} and~\ref{th:step} are checked in the Lean~4 library \cite{lean} at commit \texttt{58132d2}. In the namespace \texttt{StatMech.Network}, the inequality \eqref{eq:main} is \texttt{forest\_domination}, the condition for equality is \texttt{forest\_domination\_eq\_iff}, and the exact step \eqref{eq:mix} with $J\ge0$ is \texttt{forestGap\_insert}. The proofs use only the standard axioms of Lean. Corollaries~\ref{co:perc}, \ref{co:gauss} and~\ref{co:sk} are not formalized.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, write the Lean proofs, run numerical checks of the statements, carry out separate informal checks of the arguments and draft the manuscript. The informal checks do not constitute peer review.


\begin{thebibliography}{10}
\small\raggedright\setlength{\itemsep}{3pt}
\bibitem{AB} E. Abbe and E. Boix-Adser\`a, An information-percolation bound for spin synchronization on general graphs, \emph{Ann. Appl. Probab.} \textbf{30} (2020), 1066--1090. \DOI{10.1214/19-AAP1523}.
\bibitem{ALR} M. Aizenman, J. L. Lebowitz and D. Ruelle, Some rigorous results on the Sherrington--Kirkpatrick spin glass model, \emph{Commun. Math. Phys.} \textbf{112} (1987), 3--20. \DOI{10.1007/BF01217677}. Addendum: \textbf{116} (1988), 527. \DOI{10.1007/BF01229207}.
\bibitem{BCHS} R. Bauerschmidt, N. Crawford, T. Helmuth and A. Swan, Random spanning forests and hyperbolic symmetry, \emph{Commun. Math. Phys.} \textbf{381} (2021), 1223--1261. \DOI{10.1007/s00220-020-03921-y}.
\bibitem{BBC} F. Bencs, M. Borb\'enyi and P. Csikv\'ari, Random cluster model on locally tree-like graphs for all non-negative $q,w$ (2026). \arxiv{2612.19358}.
\bibitem{CHL} H. Choo, Y. Han and J. O. Lee, Universality of the fluctuations of the free energy in generalized Sherrington--Kirkpatrick models and the log likelihood ratio in spiked Wigner models (2026). \arxiv{2605.07050v3}.
\bibitem{CL} P. Contucci and J. Lebowitz, Correlation inequalities for spin glasses, \emph{Ann. Henri Poincar\'e} \textbf{8} (2007), 1461--1467. \DOI{10.1007/s00023-007-0342-8}.
\bibitem{Harris} T. E. Harris, A lower bound for the critical probability in a certain percolation process, \emph{Proc. Cambridge Philos. Soc.} \textbf{56} (1960), 13--20. \DOI{10.1017/S0305004100034241}.
\bibitem{Nishimori} H. Nishimori, Exact results and critical properties of the Ising model with competing interactions, \emph{J. Phys. C} \textbf{13} (1980), 4071--4076. \DOI{10.1088/0022-3719/13/21/012}.
\bibitem{PeiConc} Y. R. Pei, Joint concavity of Gaussian spin glass pressure in the interaction variances (2026). \DOI{10.5281/zenodo.25120695}.
\bibitem{PW} Y. Polyanskiy and Y. Wu, Application of the information-percolation method to reconstruction problems on graphs, \emph{Math. Stat. Learn.} \textbf{2} (2020), 1--24. \DOI{10.4171/MSL/10}.
\bibitem{lean} Y. R. Pei, StatMech: statistical mechanics in Lean~4 (2026). \url{https://github.com/PeaBrane/statmech-lean}.
\bibitem{Toulouse} G. Toulouse, Theory of the frustration effect in spin glasses: I, \emph{Commun. Phys.} \textbf{2} (1977), 115--119.
\end{thebibliography}
\end{document}